\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,hcentering,textwidth=159mm,textheight=243mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,67,92}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Prescribed gaps at the mean spacing scale between sums of two squares},pdfauthor={Asbj{\o}rn Kvalheim},
  pdfsubject={Analytic number theory},
  pdfkeywords={sums of two squares, gap distribution, sieve methods, point scatterers}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}

\newcommand{\HH}{\mathbb H}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}

\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\PSL}{\mathrm{PSL}_2}

\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\trans}{\mathsf T}
\newcommand{\SG}{\mathfrak S}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textup{doi:#1}}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}}
\begin{document}
\title[Prescribed gaps between sums of two squares]{Prescribed gaps at the mean spacing scale between sums of two squares}
\author{Asbj{\o}rn Kvalheim}
\date{29 December 2026. Preprint}

\begin{abstract}
Fix \(C>0\) and put \(H=\lfloor C\sqrt{\log X}\rfloor\).
For every integer \(1\le d\le H\), the number of pairs of consecutive
sums of two squares in \((X/2,X]\) at distance \(d\), with both
neighbouring gaps greater than \(H\), is of order
\[
 \frac{X}{\log X}\prod_{\substack{p\mid d\\p\equiv3\bmod4}}(1+1/p)
\]
uniformly in \(d\). As a consequence, every subsequential weak limit of
the normalized nearest-neighbour spacing measures has a density bounded
above and bounded away from zero on compact subintervals of
\([0,\infty)\). This also holds for the new eigenvalues of a point
scatterer on the square torus at weak coupling. The proof combines
congruence counts for matrices of given determinant with two finite
inclusion-exclusion sums. We also obtain a squarefreeness refinement
and a lower bound with a loss for longer exterior intervals.
\end{abstract}
\maketitle

\section{Introduction}

Write \(\cS=\{u^2+v^2:u,v\in\ZZ\}\), counting each integer once.
Throughout, a split prime is congruent to \(1\bmod4\) and an inert
prime to \(3\bmod4\). For \(d\ge1\) set
\[
 \SG(d)=\prod_{\substack{p\mid d\\p\ \mathrm{inert}}}(1+1/p).
\]
For \(H\ge0\) let \(G(X,d,H)\) count integers \(m\) satisfying
\[
 X/2<m<m+d\le X,\qquad
 [m-H,m+d+H]\cap\cS=\{m,m+d\}.
\]

Thus \(G(X,d,0)\) counts gaps of length \(d\). For \(H>0\) we also
require both neighbouring gaps to exceed \(H\), even if a neighbour
lies outside \((X/2,X]\).

\begin{theorem}\label{main}
Fix \(C>0\) and put \(H=\lfloor C\sqrt{\log X}\rfloor\).
Uniformly for integers \(1\le d\le H\), as \(X\to\infty\),
\[
 \SG(d)\frac{X}{\log X}\ll_C G(X,d,H)
 \le G(X,d,0)\ll \SG(d)\frac{X}{\log X}.
\]
The lower constant and the threshold for \(X\) may depend on \(C\)
alone. The upper constant is absolute.
\end{theorem}

\subsection*{Two refinements}
Put \(r_d=4\) if \(d\equiv2\bmod4\), and \(r_d=1\) otherwise.
Let \(G_{\rm sf}(X,d,H)\) count the same \(m\) with the extra conditions
\[
  r_d\mid m,\qquad m/r_d\ \text{and}\ m+d\ \text{both squarefree}.
\]
The lower bound of Theorem~\ref{main} holds for \(G_{\rm sf}\) as well.
Common prime factors are allowed, and consecutiveness is always measured
in the full sequence \(\cS\). A squarefree sum of two squares is \(1\)
or \(2\bmod4\). Thus when \(d\equiv2\bmod4\), requiring \(m+d\)
squarefree forces \(4\mid m\). A squarefree norm always has a primitive
representation.

The proof gives the following estimate with absolute constants
\(c_0,B_0>0\). Uniformly for \(1\le d\le H\le c_0(\log X)^{3/4}\),
\begin{equation}\label{quantitative}
 G_{\rm sf}(X,d,H)\gg
 \exp\left(-B_0\frac{H^2}{\log X}\right)\SG(d)\frac{X}{\log X}.
\end{equation}
The implied constant is absolute. For fixed \(C\), the choice
\(H=\lfloor C\sqrt{\log X}\rfloor\) lies in this range once
\(\log X\ge(C/c_0)^4\), and the exponential factor is at least
\(e^{-B_0C^2}\). This yields the lower bound in Theorem~\ref{main}
for every fixed \(C\). When \(H/\sqrt{\log X}\) tends to infinity,
the factor tends to zero. Section~\ref{constants} records the scale
of the constants in this argument.

\subsection*{Related results}
Hooley \cite[Theorem~2, p.~217]{H} and Indlekofer \cite[(1.3), p.~207]{I}
give lower bounds for pairs of difference one. Hooley
\cite[Theorem~3 and corollary, p.~217]{H} states the order of magnitude
for each fixed difference \(k\), with absolute comparison constants
but a threshold \(x_0(k)\). Only \(k=1\) is treated in detail
\cite[p.~209]{H}. Plaksin \cite[p.~145]{P}
gives uniform bounds for pairs without restrictions on intervening
values. In his notation take \(x=h=X/2\), \(k=d\) and a fixed
\(0<\varepsilon<1/6\). The arithmetic factor is
\(\prod_{p^\nu\parallel d,\ p\ \mathrm{inert}}\sum_{i=0}^\nu p^{-i}
\asymp\SG(d)\), by convergence of \(\prod_p(1-p^{-2})^{-1}\).
Since \(d\ll(\log X)^{3/4}\), discarding the at most \(d\) pairs
whose larger member exceeds \(X\) is negligible.
See also Cherubini and Fazzari \cite[Theorem~1.5]{CF} for fixed
shifts in class number one fields.

For sufficiently small \(C\), the lower bound for \(G\) already
follows by subtracting triples from this pair estimate. Indeed, for
\(j\ne0,d\) in \([-H,d+H]\), let \(T_j\) count triples of sums
of two squares with shifts \(0,d,j\) and \(X/2<m\le X-d\).
The upper sieve of Section~\ref{short} with \(k=2\) gives
\[
 T_j\ll \frac{\SG(d) X}{(\log X)^{3/2}}
             \prod_{\substack{p\mid j(j-d)\\p\ \mathrm{inert}}}(1-1/p)^{-1}.
\]
At inert \(p\ge7\) the excluded density is \(\nu_p/p+O(p^{-2})\)
where \(\nu_p\) counts distinct shifts modulo \(p\). Each coincidence
saves one factor \(1-1/p\) up to a relative \(1+O(p^{-2})\).
The product displayed above sums to \(O(H)\) over \(j\) by
Section~\ref{small}. Subtraction thus leaves a lower bound with
coefficient \(a-bC\) for absolute \(a,b>0\). For arbitrary fixed \(C\)
we need to control the simultaneous exclusion of all the shifts.

For consecutive values, Br\"udern and Dietmann
\cite[Theorem~1.1]{BD} treat fixed admissible differences for
binary quadratic forms. Kimmel and Kuperberg \cite[Theorem~1]{KK}
obtain positive density for two consecutive constant blocks of
prescribed reduced classes modulo a fixed odd squarefree modulus.
This controls residue classes of differences. Chen
\cite[Theorem~1, (1)--(2)]{Chen} gives at least \(X^{1-o(1)}\)
pairs for each
\(1\le d\le c\log X\,\log_3 X/\sqrt{\log_4 X}\), where
\(\log_j\) denotes the \(j\)-fold iterated logarithm, with corresponding
primitivity conditions. That range is larger. Here we obtain the order
of magnitude for each length on the mean spacing scale, with isolation
on both sides and the squarefreeness conditions above.

For extreme gaps see Dietmann et al.~\cite{DE} and Chen \cite{Chen}.
On gap moments see Plaksin \cite{PG,PC} and Kalmynin
\cite[Theorem~4 and Remark~1 in the preprint]{Kal}. We do not rely
on the disputed moment estimate. The pair estimate in \cite{P}
is a separate result.

Ding, Li and Zhang \cite[Theorem~1.3]{DLZ} study simultaneous omissions
from translates of \(\cS\). Their treatment of small primes motivates
our choice of residue classes. Their Proposition~6.3 estimates moments
in the progression average (6.3). It imposes no representation condition
at two distinguished shifts. Our proof uses a direct joint sieve for
the endpoint representations and the intervening and exterior shifts.
It uses no moment bound from \cite{DLZ}.

It is useful to distinguish a large gap from a prescribed gap.
A lower bound for the proportion of gaps exceeding any fixed multiple
of the mean spacing can also be deduced from \cite[Theorem~1.3]{DLZ}
and the short-interval result of Hooley \cite{H4}, as stated in
\cite[p.~3]{DLZ}. Indeed let \(L=\lfloor C\sqrt{\log X}\rfloor\)
and write \(F_X(t)\) for the number of \(n\in(X/2,X]\) with
\((n-t,n]\cap\cS=\varnothing\). Then \(F_X(L)\ge\delta X\)
for some \(\delta>0\). Also \(F_X(\lfloor B\sqrt{\log X}\rfloor)
\le\delta X/2\) for some sufficiently large fixed \(B>C\) and
all large \(X\). Otherwise a diagonal sequence with \(B\) increasing
arbitrarily slowly would contradict Hooley's result. Each gap contributes
at most \(\lfloor B\sqrt{\log X}\rfloor\) to the difference,
and must exceed \(L\) to contribute. This gives
\(\gg_C X/\sqrt{\log X}\) such gaps. This argument leaves their
individual lengths undetermined. The lower bound in Theorem~\ref{main}
works for \emph{each} length separately and additionally controls both
neighbouring gaps.

Let \(0=s_0<s_1<\cdots\) enumerate \(\cS\), write \(N(X)=\#\{j:s_j\le X\}\)
and put \(a_X=X/N(X)\). We use \(\delta_x\) for unit mass at \(x\).

\begin{corollary}\label{spacing}
The probability measures
\[
 \mu_X=\frac1{N(X)}\sum_{s_j\le X}
        \delta_{(s_{j+1}-s_j)/a_X}
\]
are tight as \(X\to\infty\). For every \(B>0\), there are constants
\(0<c_B<C_B<\infty\) such that every subsequential weak limit of
\(\mu_X\) has a Lebesgue density \(f\) with
\(c_B\le f(t)\le C_B\) for almost every \(t\in[0,B]\).
The same conclusions hold for the spacings of consecutive new
eigenvalues of a point scatterer on the square torus with fixed
extension parameter in the weak coupling regime, normalized by
their mean spacing.
\end{corollary}

\begin{corollary}\label{intervals}
For fixed \(\lambda>0\), put \(L=\lfloor\lambda\sqrt{\log X}\rfloor\).
For each \(k\in\{0,1,2\}\) there are \(\gg_\lambda X\) integers
\(1\le t\le X\) for which \(\#((t,t+L]\cap\cS)=k\).
\end{corollary}

Freiberg, Kurlberg and Rosenzweig \cite[Theorem~1.2]{FKR}
deduce exponential spacings and Poisson interval counts under
averaged higher correlation hypotheses. Our results give bounds
without these hypotheses. The existence and identification of a
spacing limit remain open here. The case \(k=0\) of
Corollary~\ref{intervals} also follows from \cite[Theorem~1.3]{DLZ}.

\subsection*{Proof strategy}
We encode the two representations by a matrix of prescribed determinant.
We restrict the Gaussian prime factors to bound multiplicity, and
remove offsets using small inert primes. We then apply the same
short sieve to the endpoint conditions and to the event that any
specified \(t\le k\) remaining offsets have no divisibility witness.
Its relative error is exponentially small in \(k\). An odd Bonferroni
sum over subsets of offsets is effective because the
expected number left in the local model is \(O(H\sqrt{k/\log X})\).
To handle growing \(H\), we bound the probability of covering every
offset by revealing the first witness for each of the earlier offsets.

\subsection*{Methodology, author contribution and use of AI}
Asbj{\o}rn Kvalheim proposed the original hypothesis and directed the
research. He set the mathematical priorities, decided which approaches
to pursue and requested attempts to disprove Theorem~1 and to find
equivalent results in the literature.

The project began with almost-prime midpoints and the selection of
Gaussian prime factors. OpenAI's ChatGPT Astra 6.3 Pro developed the
extension to prescribed gaps, formulated the refinements and drafted
the proofs and most of the text. Its contributions included the sieve,
the conditioning argument and the estimates for the constants. It also
assisted with the literature search and wrote the original verification
code. Anthropic's Claude Opus 5.5 reviewed earlier drafts. OpenAI's
Codex helped prepare this preprint and ported the two C++ checks
to Python with NumPy.

The Python programs in \texttt{anc/} check local counts,
conditioning, numerical inequalities and gap counts for
\(X=10^6,10^8,10^9\) and \(C=1,2,3\). The proofs do not rely on
these computations. No claim of complete human verification or formal
proof checking is made.

\section{A short sieve and the upper bound}\label{short}

We use the elementary estimates, for either odd residue class \(r\bmod4\),
\begin{equation}\label{mert}
 \sum_{\substack{p<z\\p\equiv r\bmod4}}\frac1p
 =\tfrac12\log\log z+O(1).
\end{equation}
For instance take \(s=1+1/\log z\) in the logarithms of the Euler
products for \(\zeta(s)\) and \(L(s,\chi_4)\), using
\(L(1,\chi_4)=\pi/4\). Replacing \(p^{-s}\) by \(1/p\) up to \(z\)
costs \(O(1)\) since \(\sum_{p\le z}(\log p)/p\ll\log z\).
The tail is \(O(1)\) by partial summation using
\(\pi(t)\ll t/\log t\).

\begin{lemma}\label{bon}
Fix an integer \(k\ge1\). Put \(M=128k,\ D_k=2M+4\), and
\(z=z(k)=X^{1/(1000D_k)}\). Let \(\cP\) be any set of odd primes below \(z\).
For indicators \(B_p\), put \(D=\prod_{p\in\cP}(1-B_p)\).
There are polynomials \(L_0,U_0\) with
\[
 L_0\le D\le U_0,\qquad U_0\ge0
\]
on all zero-one inputs. Each monomial is
\(\prod_{p\mid e}B_p\) with \(e\) squarefree, \(e\le X^{1/1000}\).
The absolute values of the coefficients are \(O(1+\log\log X)\).
For independent inputs with probabilities
\(b_p\le\min(1/2,2k/p)\), writing \(V=\prod_p(1-b_p)\), one has
\[
 \EE L_0\ge(1-e^{-100k})V,\qquad \EE U_0\le(1+e^{-100k})V .
\]
All implied constants here are absolute, also for varying \(k\).
\end{lemma}

\begin{proof}
Group the primes in \([\sqrt{z_i},z_i)\) for \(z_i=z^{2^{-i}}\),
\(i\ge0\). Retain nonempty groups only. For \(v_i\) hits in the
\(i\)-th group set \(j_i=M+2i\) and
\[
 U_i^*=\sum_{l=0}^{j_i}(-1)^l\binom{v_i}{l},\qquad
 U_0=\prod_i U_i^*,\qquad
 L_0=U_0-\sum_i\binom{v_i}{j_i}\prod_{a\ne i}U_a^* .
\]
The alternating partial sum for \(v_i>0\) equals
\(\binom{v_i-1}{j_i}\). Thus, with \(D_i=\one_{v_i=0}\),
\(0\le U_i^*-D_i\le\binom{v_i}{j_i}\). Telescoping
\(\prod U_i^*-\prod D_i\) and bounding each other factor by \(U_a^*\)
gives the pointwise inequalities.
Expanding each binomial over distinct subsets gives the coefficient
bound, since there are \(O(1+\log\log X)\) groups. The support follows
from \(\sum_i(M+2i)2^{-i}=D_k\).

In one group the sum of the probabilities is at most \(8k\). Indeed
\(\sum_{\sqrt{x}\le p<x}1/p\le4\) for \(x\ge2\) by using
\(\lfloor x/p\rfloor\ge x/(2p)\) and \(\log p\ge(\log x)/2\)
in \(\sum_{p\le x}\lfloor x/p\rfloor\log p\le x\log x\).
Thus the no-hit probability \(t_i\) is at least \(e^{-16k}\), and
\(\EE\binom{v_i}{j_i}\le(8k)^{j_i}/j_i!\).
Successive terms in the following sum have ratio at most \(1/256\).
Using \(M!\ge(M/e)^M\), we have
\[
 b_*=\sum_{i\ge0}e^{16k}(8k)^{j_i}/j_i!
 \le \frac{256}{255}e^{16k}(e/16)^{128k}<e^{-200k}.
\]
Independence gives \(\EE U_0\le V e^{b_*}\). Each expected
correction divided by \(V\) is at most
\(e^{b_*}(8k)^{j_i}/(j_i!t_i)\).
Thus \(\EE L_0\ge V(1-b_*e^{b_*})\), proving the claim.
\end{proof}

For the upper bound count all pairs of sums of two squares with
\(1\le m\le X\) and gap \(d\), including nonconsecutive pairs.
An inert prime dividing a sum of two squares divides both coordinates.
Thus \(p\parallel m\) or \(p\parallel m+d\) is forbidden for inert \(p\).
Use \(k=1\) and these events for inert primes below \(z(1)\), ignoring the prime 3.
Their probabilities modulo \(p^2\) are
\[
 b_p=
 \begin{cases}
  2(p-1)/p^2 & (p\nmid d),\\
  1/p+O(p^{-2}) & (p\mid d).
 \end{cases}
\]
In the second line the union lies in a single class modulo \(p\)
and misses at most one lift. These probabilities satisfy
Lemma~\ref{bon}. Expanding \(U_0\), the Chinese remainder theorem
gives the independent main term \(X\EE U_0\), with total error
\[
 |\mathrm{error}|\ll (1+\log\log X)\sum_{e\le X^{1/1000}} e^2\ll X^{0.004},
\]
since the period of each monomial divides \(e^2\).
By \eqref{mert} the product \(V\) is \(\ll\SG(d)/\log X\).
Indeed the ratio of the two possible local avoidance probabilities,
with and without \(p\mid d\), is \(1+1/p+O(p^{-2})\).
This proves the upper bound. Keeping only the event \(p\parallel m\)
gives \(N(X)\ll X/\sqrt{\log X}\).

\section{Counting matrices in one residue class}\label{spec}

For \(A=\left(\begin{smallmatrix}a&b_1\\c&f\end{smallmatrix}\right)\)
of determinant \(h>0\) put \(F(A)=a^2+b_1^2+c^2+f^2\).
Act on the hyperbolic plane \(\HH\) by fractional linear maps.
Then
\[
 2\cosh d_{\HH}(i,Ai)=F(A)/h
\]
by substituting \(Ai=(ac+b_1f+ih)/(c^2+f^2)\).
Set \(\Gamma=\SL(\ZZ)\), \(\Gamma_l=\SL(\ZZ/l\ZZ)\).

\begin{lemma}\label{count}
Let \(B\) be an integral matrix with \(1\le\det B=h\le(\log X)^2\).
Let \(l\) be a positive multiple of \(4\) and \(g\in\Gamma_l\).
For \(0\le U_1<U_2\le 10X\) one has, uniformly in these data,
\[
 \#\{\gamma\in\Gamma:\gamma\bmod l=g,\ U_1<F(\gamma B)\le U_2\}
 =\frac{6(U_2-U_1)}{h|\Gamma_l|}
 +O\big(X^{11/12}\log X\big).
\]
\end{lemma}

\begin{proof}
Reduction onto \(\Gamma_l\) is surjective. Over a prime power ring a
unimodular column contains a unit, so elementary row operations reduce
a determinant-one matrix to diagonal form. The identity
\[
 E_{12}(u) E_{21}(-u^{-1}) E_{12}(u)
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
\]
and its case \(u=1\) express diagonal matrices as products of
elementary matrices. These operations lift independently by the
Chinese remainder theorem.

Take a lift \(\gamma_0\) of \(g\). The image \(\Lambda\) of the
principal kernel in \(\PSL(\ZZ)\) has index \(|\Gamma_l|/2\), and
each element in \(\Lambda\) has exactly one lift congruent to \(I\).
Consequently our count up to a cutoff \(U\ge2h\) equals
\[
 \#\{\sigma\in\Lambda:d_{\HH}(i,\sigma w)\le R\},\qquad
 w=\gamma_0 Bi,\qquad 2\cosh R=U/h.
\]
We count group elements. The area of \(\Lambda\backslash\HH\) is
\(\pi|\Gamma_l|/6\) for area measure \(\dd x\dd y/y^2\).

Let \(K_r\) be the integral operator on this surface with kernel
\(\sum_{\sigma\in\Lambda}\one_{d_{\HH}(x,\sigma y)\le r}\).
Its row and column integrals equal the disk area \(V_r=2\pi(\cosh r-1)\).
We use the bound
\begin{equation}\label{op}
 \|K_r|_{\one^\perp}\|_{2\to2}\ll(1+r)e^{3r/4}.
\end{equation}
For the spectral decomposition and Selberg transform we use
Bruggeman, Grunewald and Miatello \cite[\S\S4.1--4.2, (24)--(26), (35)]{BGM}
in dimension one. In their notation the spectral parameter is \(it\)
for eigenvalue \(1/4+t^2\). For a smooth compactly supported radial
kernel the multiplier is its integral against \(y^{1/2+it}\) centred
at \(i\), on both eigenfunctions and Eisenstein series. This also
holds for the disk. Indeed smooth radial approximations converging
in hyperbolic \(L^1\), supported in a fixed larger disk, give
operator-norm convergence by the row and column integral bounds
applied to the absolute difference. The integrals defining the
multipliers converge uniformly for \(|\Im t|\le1/2\) by compact support.
At height \(y=e^u\) the horizontal width of the disk is
\(2\sqrt{2e^u(\cosh r-\cosh u)}\) for \(|u|\le r\).
Its multiplier is therefore
\[
 2\sqrt2\int_{-r}^r(\cosh r-\cosh u)^{1/2} e^{itu}\dd u .
\]
Selberg's \(3/16\) bound \cite{Sel} gives \(|\Im t|\le1/4\)
on the nonconstant discrete spectrum. The continuous spectrum has
real \(t\). Taking absolute values proves \eqref{op} uniformly in
the level.

Take \(\rho=X^{-1/12}\). Periodize the indicators of disks of radius
\(\rho\) about \(i,w\), divided by their area, to obtain functions
\(f_i,f_w\) of integral one. Both have norm \(\ll\rho^{-1}\).
In fact the principal group is torsion-free here, since an integral
elliptic lift has trace \(-1,0\) or \(1\), impossible modulo \(l\).
For a nonidentity \(\sigma\), the conjugate
\((\gamma_0 B)^{-1}\sigma(\gamma_0 B)\) has determinant one and entries
in \(h^{-1}\ZZ\). Its squared norm is therefore at least \(2+h^{-2}\)
since it cannot fix \(i\). In fact a fixed point in \(\HH\) would make
\(\sigma\) elliptic or trivial. Distinct translates of \(w\) are separated
by \(\gg 1/h\), and the same reasoning with \(h=1\) applies to \(i\).
The periodized disks about each centre thus have disjoint interiors
for sufficiently large \(X\).

Unfolding the two factors in \(\langle K_r f_i,f_w\rangle\) averages
the disk count over both displaced centres. For \(R\ge2\rho\),
the two choices \(r=R-2\rho,R+2\rho\) bracket the sharp count.
The constant contribution is
\[
 \frac{6V_r}{\pi|\Gamma_l|}
 =\frac{6U}{h|\Gamma_l|}+O(1+\rho X).
\]
The remaining contribution is \(\ll X^{3/4}(\log X)\rho^{-2}\)
by \eqref{op}. For smaller \(R\) separation gives \(O(1)\), and for
\(U<2h\) the count is zero. Subtracting the two cutoff estimates proves
the lemma.
\end{proof}

\section{The representation and its local probabilities}\label{forms}

Take \(1\le d\le H\le c_0(\log X)^{3/4}\), where \(0<c_0\le1\)
will be fixed in Section~\ref{lower}. Let \(d_{\rm odd}\) be the odd part of \(d\), and let \(b\)
run over squarefree divisors of \(d\) supported on split primes, including
\(b=1\). Put \(h=d/b\). We seek
\[
 m=bx,\qquad m+d=b(x+h),\qquad \gcd(x(x+h),d_{\rm odd})=1.
\]
Multiplication by \(b\) preserves membership in \(\cS\) since all its
prime factors split in \(\ZZ[i]\). The choices of \(b\) are disjoint
as \(\gcd(m,d_{\rm odd})=b\).

For an integral matrix \(A\) of determinant \(h\) in the notation
of Section~\ref{spec}, set
\[
 z_\pm=a\pm f+i(b_1\mp c),\qquad |z_\pm|^2=F(A)\pm 2h .
\]
We will require \(z_\pm\in 2\ZZ[i]\), so that
\begin{equation}\label{x}
 x=\frac{F(A)-2h}4=|z_-/2|^2,\qquad x+h=|z_+/2|^2 .
\end{equation}
The size condition \(X/2< m\le X-d\) is the interval
\begin{equation}\label{range}
 U_1=2X/b+2h < F(A)\le 4(X-d)/b+2h=U_2,\qquad
 \Delta=U_2-U_1=(2X-4d)/b .
\end{equation}

\subsection{Row lattices and parity}

Use the sublattices of \(\ZZ^2\) of index \(h\) with cyclic quotient,
choosing for each one a positive basis with row matrix \(B\) of determinant
\(h\). Its other positive bases are exactly \(A=\gamma B\) for
\(\gamma\in\Gamma\), once each. For \(p^j\parallel h\) the local
lattice is the inverse image modulo \(p^j\) of a free line generated
by a primitive vector \(v\). Indeed the lattice is the kernel of a
surjection onto \(\ZZ/h\ZZ\), and locally a primitive linear functional
has such a line as its kernel. Conversely every such line occurs, and
the local choices are independent by the Chinese remainder theorem.
Each prescribed direction modulo \(p\) has \(p^{j-1}\) lifts, as is
seen by normalizing a unit coordinate to one.

At every odd \(p\mid h\) require \(v^\trans v\ne0\bmod p\), with
\(v\) regarded as a column. Write \(B=u v^\trans\bmod p\) with
\(u\ne0\). At \(p=2\) dividing \(h\) impose the same rank-one
factorization \(B=u v^\trans\bmod2\) with \(u\ne0\) and require
\(v=(1,1)^\trans\bmod2\).
Write \(\chi_p=\chi_4(p)\) for odd \(p\).
There are \(p-\chi_p\) admissible directions at an odd prime, since the
isotropic lines number \(1+\chi_p\). Thus the number of retained bases
\(B\), one per lattice, is
\begin{equation}\label{basis}
 h\,2^{-\one_{2\mid h}}\prod_{\substack{p\mid h\\p>2}}(1-\chi_p/p).
\end{equation}
In particular it is \(X^{o(1)}\).

For odd \(h\) first require \(A=\gamma B=I\bmod2\), a fraction \(1/6\).
For even \(h\) require \(\gamma u=(1,1)^\trans\bmod2\), a fraction
\(1/3\), so all four entries of \(A\) are odd. Both choices give
\(z_\pm\in2\ZZ[i]\). We refine these tests modulo \(8\) to ensure
\begin{equation}\label{two}
 r_d\mid x,\qquad 4\nmid x/r_d,\qquad 4\nmid x+h .
\end{equation}
Here \(b\equiv1\bmod4\), so \(r_d=r_h\). Left multiplication by
\(E_{12}(u')\), adding \(u'\) times the second row to the first, is a
bijection on the classes of \(\gamma\) modulo 8.

If \(h\) is odd, the real parts of \(z_\pm/2\) have opposite parities,
and the imaginary parts have the same parity. Require both imaginary
parts to be odd. Exactly half the classes qualify, since \(E_{12}(2)\)
toggles these parities. The norms are \(1\) and \(2\bmod4\) in some order.

If \(h\) is even, both coordinates of \(z_-/2\) have parity opposite
to their counterparts in \(z_+/2\). For \(4\mid h\) both norms must
then be odd. For \(2\parallel h\) their residues modulo 4 are \(0,2\)
in some order. Require \(x+h\equiv2\bmod4\) in the latter case,
retaining half by \(E_{12}(2)\), which toggles both coordinates.
Now \(z_-/4\in\ZZ[i]\). Require its coordinates not both even.
Their parities are determined by \(z_-\bmod8\), and
\(x/4=|z_-/4|^2\) is then \(1\) or \(2\bmod4\).
At least half the classes remain since \(E_{12}(4)\) preserves the
previous conditions and changes \(z_-/4\) by \(c+if\), with \(c,f\)
odd. This proves \eqref{two}. Combined with the factor at 2 in
\eqref{basis}, the retained proportion is at least \(1/24\) in all
cases. These choices affect only the 2-primary component.

\subsection{Local counts at odd primes}

In all probability statements about \(\gamma\) we use the uniform
law on \(\Gamma_l\) for a modulus divisible by the relevant prime
powers. Laws at distinct primes are independent by the Chinese
remainder theorem.

Suppose first that \(p\nmid h\). Then \(A=\gamma B\) is uniform
among matrices of determinant \(h\). The map to \(z_-,z_+\) is
invertible in the four coordinates at odd primes.
The number of representations of a nonzero residue by a sum of two
squares over \(\FF_p\) is \(p-\chi_p\), by factorization into two
independent linear forms at split primes and by the norm from
\(\FF_{p^2}\) at inert primes. Each such pair has \(p\) lifts
representing any prescribed lift modulo \(p^2\), by the nonzero
gradient. Since \(|\Gamma_p|=p(p^2-1)\) and each matrix has \(p^3\)
lifts to \(\Gamma_{p^2}\), we obtain, when \(t(t+h)\ne0\bmod p\),
\begin{equation}\label{reg}
 \PP(x=t\bmod p^j)
 =\frac{p-\chi_p}{p^j(p+\chi_p)},\qquad j=1,2 .
\end{equation}
The group order follows by choosing a nonzero first column and
one of \(p\) second columns. The lift count follows by the nonzero
differential of the determinant.

If \(p\mid h\) is odd, then \(A=(\gamma u)v^\trans\bmod p\).
The vector \(\gamma u\) is uniform among the \(p^2-1\) nonzero
vectors. Both endpoints in \eqref{x} are units exactly when
\((\gamma u)^\trans(\gamma u)\ne0\bmod p\). This has probability
\begin{equation}\label{unit}
 (p-\chi_p)/(p+1).
\end{equation}
Conditionally, \(x\bmod p\) is uniform among units. The same holds
modulo \(p^2\). Indeed the lifts of \(\gamma\) are obtained by left
multiplication of one lift by \(I+pD_1\) with \(D_1\) traceless modulo
\(p\). The change in \(F(A)\) is
\(2p\,\mathrm{tr}(D_1 A A^\trans)\bmod p^2\).
The matrix \(A A^\trans\) modulo \(p\) is nonzero of rank one
by our choice of \(v\). It is not scalar, so this linear functional
is nonzero on the traceless matrices. All lifts of \(x\) therefore
occur equally often.

\subsection{Split primes and multiplicity}
For the lower bound take an odd integer
\(1\le k\le 10^{-7}\sqrt{\log X}\), to be specified in
Section~\ref{lower}. Use \(z=z(k)\) of Lemma~\ref{bon}. Uniformly,
\begin{equation}\label{cutoff}
 \log z\ge \frac{\log X}{260000k}\ge 38\sqrt{\log X}.
\end{equation}
At a split prime \(p<z\) with \(p\nmid d\) choose a root \(\iota_p\)
of \(-1\bmod p\). Reject a matrix if either \(z_+\) or \(z_-\)
vanishes on substituting \(\iota_p\) for \(i\) modulo \(p\),
or if \(p^2\mid x(x+h)\). The rejected fraction is
\begin{equation}\label{split}
 b_p=\frac{2}{p+1}+\frac{2(p-1)}{p^2(p+1)},\qquad
 1-b_p=\frac{p-1}{p+1}(1-2/p^2).
\end{equation}
Indeed, for either sign the chosen line contains \(p\) points of
norm zero and the other vector has \(p-1\) choices at its prescribed
nonzero norm. The two signs give disjoint events since \(p\nmid h\). This gives
\(2p(p-1)/|\Gamma_p|=2/(p+1)\). Outside the chosen line, a vector of
norm zero must be one of the \(p-1\) nonzero points on the other
isotropic line. For each of the \((p-1)^2\) pairs per sign, both
norm gradients are nonzero. Of the \(p^3\) lifts, \(p^2\) give
norm zero modulo \(p^2\) for the chosen sign, as each vector then
has \(p\) lifts. This proves \eqref{split}. In particular
\(b_p\le2/p\).

We bound the number of matrices for fixed \(b,m\) satisfying
\eqref{x}, the unit conditions and all these split prime tests.
Indeed in the Euclidean
ring \(\ZZ[i]\) the split prime powers in either norm can be allocated
between two conjugate factors. Avoiding the chosen prime ideal forces
the full exponent to lie at its conjugate, even for higher powers.
Split primes dividing \(d\) cannot occur by the unit conditions.
The prime over 2 and the inert factors allow just one choice each.
The remaining split primes are \(\ge z\), with total exponent at
most \(2\log X/\log z\) in \(x(x+h)\).
Multiplying the two unit counts and using \(j+1\le2^j\) gives
at most \(16\cdot 2^{2000D_k}\le e^{400000k}\) possible pairs \(z_-,z_+\).
Each pair determines at most one matrix. This bound also applies
after summing over the disjoint row lattices.

\section{Removing neighbouring shifts}\label{shifts}

Set
\[
 Y=\frac{\log X}{\sqrt{\log\log X}},\quad
 Q=\prod_{\substack{p\le Y\\p\ \mathrm{inert}}}p^2,\quad
 \rho_2=\prod_{\substack{p\le Y\\p\ \mathrm{inert}}}(1-1/p).
\]
In particular \(Y>10H\) for all sufficiently large \(X\) and
\(Q=X^{o(1)}\) by the Chebyshev bound.
By \eqref{cutoff}, \(Y<z\) throughout our range.

\subsection{Small primes}\label{small}

Fix \(b,B\) from Section~\ref{forms}. Impose the parity condition
there, and require \(x(x+h)\ne0\bmod p\) at all odd primes
dividing \(d\) and all inert primes \(p\le Y\). These tests can be
performed on \(\gamma\bmod l_0\) where
\[
 l_0=8Q\prod_{\substack{p\mid d\\p\ \mathrm{split}}}p=X^{o(1)} .
\]
All unit conditions concern only odd primes. For instance, if
\(h\equiv2\bmod4\), then both \(x\) and \(x+h\) are even since
\(F(A)\equiv4\bmod8\).
Write \(\alpha_{b,B}\) for the probability of the parity and unit
conditions. The bound at 2 is uniform in \(B\).
At an odd \(p\mid h\) the factor is \eqref{unit}.
At an odd \(p\nmid h\) included in the tests the factor is
\begin{equation}\label{unitreg}
 (p-2)(p-\chi_p)/(p(p+\chi_p)).
\end{equation}

Consider the set of offsets
\[
 \cJ=\{j\in\ZZ:-H\le j\le d+H,\ j\ne0,d\}.
\]
An offset \(j\) is removed if \(p\parallel m+j\) for at least one
inert \(p\le Y\). Then \(m+j\notin\cS\). Condition on our tests,
keeping the uniform law on the allowed classes modulo \(l_0\).
For inert \(p\le Y\), the variable \(m=bx\bmod p^2\) is uniform
over the classes avoiding \(0,-d\bmod p\) by \eqref{reg} and
\eqref{unit}, including their lifting statements. Here \(p\nmid b\).
For \(p\mid j(j-d)\) removal at \(p\) is impossible. Otherwise its probability is
\((p-1)/(p(p-2))\) if \(p\nmid d\), and \(1/p\) if \(p\mid d\).
For \(n\ne0\) put \(f(n)=\prod_{p\mid n,\ p\ \mathrm{inert}}(1-1/p)^{-1}\).
By independence across primes the expected number of unremoved offsets
is at most
\[
 \rho_2\sum_{j\in\cJ}f(j(j-d))
 \le \rho_2\sum_{j\in\cJ}f(j)f(j-d)
 \le 2\rho_2\sum_{1\le n\le2H}f(n)^2 .
\]
The last step follows by Cauchy--Schwarz since each of \(|j|,|j-d|\)
takes each positive value at most twice. Expanding \(f(n)^2\) over
squarefree divisors and bounding the count of multiples of \(r\)
by \(2H/r\) gives
\[
 \sum_{1\le n\le2H} f(n)^2
 \le 2H\prod_{p\ \mathrm{inert}}
  \left(1+\frac{(1-1/p)^{-2}-1}{p}\right)
 \le 2H e^{3/2}.
\]
Indeed the logarithm of the product is at most
\(\sum_{n\ge3}(1/(n(n-1))+1/(n-1)^2)\le 1/2+1\).
Thus the expectation is at most \(4e^{3/2}H\rho_2<18H\rho_2\).
By Markov's inequality at least half the allowed classes leave at
most \(36H\rho_2\) offsets. In each such good class let \(J\) be the
remaining set and write \(s=|J|\). By \eqref{mert},
\begin{equation}\label{remaining}
 s\le36H\rho_2\ll H/\sqrt{\log Y},\qquad s/Y=o(1)
\end{equation}
uniformly, including when \(J\) is empty.

\subsection{Joint counts for a fixed subset of offsets}
Fix \(b,B\) and a good class of \(\gamma\bmod l_0\).
For \(Y<p<z\) inert require \(p\nmid x(x+h)\). For \(j\in J\)
call \(p\parallel m+j\) a witness at \(j\). It rules out \(m+j\in\cS\).
Call \(j\) uncovered if no inert prime in this range is a witness.
For a subset \(S\subseteq J\), \(t=|S|\le k\), let \(N_S\) count
the matrices in our class satisfying \eqref{range}, the split
tests of \eqref{split}, and the new inert endpoint tests, for which
every \(j\in S\) is uncovered.

All offsets in \(J\) are distinct modulo each such inert \(p\)
and avoid \(0,d\bmod p\), since \(p>10H\). Also \(p\nmid bd\).
By \eqref{reg}, at this prime
\[
 \begin{aligned}
 c_p&=\PP(p\mid x(x+h))=1-\frac{(p-2)(p+1)}{p(p-1)}
     =\frac2{p(p-1)},\\
 a_p&=\PP(p\parallel m+j)=(p-1)\frac{p+1}{p^2(p-1)}
     =\frac{p+1}{p^2}.
 \end{aligned}
\]
The latter test admits \(p-1\) regular lifts modulo \(p^2\).
The forbidden events are pairwise disjoint. The single test at \(p\)
therefore has probability \(c_p+t a_p\), which is at most
\(\min(1/2,2k/p)\) uniformly for large \(X\),
since \(k/Y=o(1)\).

Define
\[
 M_*=\frac{6\Delta}{h|\Gamma_{l_0}|},\quad
 V_d=\prod_{\substack{p<z,\ p\ \mathrm{split}\\p\nmid d}}(1-b_p),
 \quad V_I=\prod_{\substack{Y<p<z\\p\ \mathrm{inert}}}(1-c_p),\quad
 W=M_*V_dV_I .
\]
Let \(I\) denote the set of inert primes \(Y<p<z\).
Put
\[
 u_p=\frac{a_p}{1-c_p}=\frac{p-1}{p(p-2)},\quad
 w=\prod_{p\in I}(1-u_p),\qquad
 w_t=\prod_{p\in I}(1-tu_p).
\]
We claim, with \(\epsilon_k=e^{-100k}\), that
\begin{equation}\label{transfer}
 \big|N_S-W w_t\big|\le \epsilon_k W w_t+O(X^{0.93}).
\end{equation}
Apply Lemma~\ref{bon} to the single collection of split and inert tests
just described. A monomial with index \(e\) depends only on
\(\gamma\bmod l\), with \(l=l_0 e^2\) and \((e,l_0)=1\).
Every test is a single indicator at its prime, even when it
is a union of several forbidden classes. Summing Lemma~\ref{count}
over the permitted classes modulo \(l\) gives \(M_*\) times the
product of the local probabilities by the Chinese remainder theorem.
Here \(|\Gamma_l|\le l^3\) by the group orders and lift counts in
Section~\ref{forms}. The total error for either polynomial satisfies
\[
 |\mathrm{error}|\ll (1+\log\log X)\sum_{e\le X^{1/1000}}
       (l_0e^2)^3X^{11/12}\log X
 \ll X^{11/12+7/1000+o(1)}\ll X^{0.93}.
\]
At an inert prime the avoidance probability is exactly
\(1-c_p-ta_p=(1-c_p)(1-tu_p)\). The independent avoidance
product is therefore \(V_d V_I w_t\), proving
\eqref{transfer}. In particular, we have used independence only for
the main term of a finite expansion.

\section{An odd truncation and the lower bound}\label{lower}
\subsection{A finite probability bound}
Fix the same good class. For each prime \(p\in I\) make one
independent draw with values in \(J\cup\{*\}\). Each label in \(J\)
has probability \(u_p\), and the blank \(*\) has probability \(1-su_p\).
This is a probability law by \eqref{remaining}, since
\(s\max_{p\in I}u_p=o(1)\). A label is hit if it occurs at least once.
For \(0\le t\le s\), the probability that a given set of \(t\) labels
is missed is exactly \(w_t\). Also \(w_t\le w^t\) since
\(1-tu_p\le(1-u_p)^t\). This model describes the main terms of
\eqref{transfer}. No independence is assumed for integer pairs.

\begin{lemma}\label{occupancy}
For sufficiently large \(X\) we have
\(\PP(\text{all labels hit})\ge(1-2w)^s\ge e^{-4sw}\).
\end{lemma}
\begin{proof}
By \eqref{mert} and \eqref{cutoff}, using \(u_p=1/p+O(p^{-2})\),
\[
 w\ll\sqrt{\log Y/\log z}=o(1).
\]
Order the labels arbitrarily. Suppose the first \(i<s\) have been
hit. Partition this event by their least witness primes \(p_1,\ldots,p_i\),
which are necessarily distinct. On any part of positive probability
these \(i\) draws are fixed. At each other \(p\), precisely the earlier
labels \(a\le i\) with \(p_a>p\) are forbidden. These restrictions
factor by prime, so the remaining draws are conditionally independent.
The conditional probability of hitting label \(i+1\) at such a prime is
\[
 \frac{u_p}{1-u_p\,\#\{a\le i:p_a>p\}}\ge u_p .
\]
Thus the probability of missing it everywhere is at most
\[
 \prod_{p\in I\setminus\{p_1,\ldots,p_i\}}(1-u_p)
 \le w(1-\max_{p\in I}u_p)^{-i}\le 2w
\]
because \(i\max u_p\ll s/Y=o(1)\) by \eqref{remaining}. Averaging
over the parts preserves the bound \(2w\). Each conditioning event
in the induction therefore has positive probability, starting from
\(i=0\). Finally \(\log(1-2w)\ge-4w\) for \(w\le1/4\). The empty
set of labels is covered with probability one.
\end{proof}

\subsection{Choice of truncation and total error}
By \eqref{remaining} and the estimate for \(w\), we have
\(sw\le A_1 H\sqrt{k/\log X}\) for some absolute \(A_1\), since
\(\log X/\log z\le260000k\). Fix \(K\ge\max(1,(100A_1)^2)\),
then take \(0<c_0\le1\) with \(Kc_0^2\le10^{-7}/2\).
Let \(k\) be the least odd integer at least \(K(1+H^2/\log X)\).
Rounding increases the argument by less than two. Consequently
\[
 k\le K+2+Kc_0^2\sqrt{\log X}\le10^{-7}\sqrt{\log X}
\]
for sufficiently large \(X\). The lower bound \(k\ge KH^2/\log X\)
now yields \(sw\le A_1 k/\sqrt K\le k/100\). The choices are uniform
in \(d\), the lattice and the good class.

Among the \(N_\varnothing\) matrices let \(N_{\rm cov}\) count
those with no uncovered offset. By odd Bonferroni truncation,
\[
 N_{\rm cov}\ge\sum_{t=0}^{\min(k,s)}(-1)^t
                   \sum_{\substack{S\subseteq J\\ |S|=t}}N_S .
\]
Indeed a matrix with \(v>0\) uncovered offsets contributes
\(-\binom{v-1}{k}\le0\), and one with none contributes one.
Binomial coefficients beyond the size of the set are zero.
We have \(W=X^{1-o(1)}\) since \(\Delta/h=(2X-4d)/d\),
\(l_0=X^{o(1)}\), \(V_I\gg1\) and \(V_d\gg1/\log z\gg1/\log X\)
by \eqref{split} and \eqref{mert}. Since \(s=o(\log X)\) by \eqref{remaining}, the sum of the
absolute errors in \eqref{transfer}, divided by \(W\), is at most
\[
 O(2^sX^{0.93}/W)=X^{-0.07+o(1)}=O(X^{-0.06}).
\]
For the relative errors we use
\(\sum_{t=0}^s\binom{s}{t}w_t\le(1+w)^s\le e^{sw}\).
Combining these estimates gives
\[
 \frac{N_{\rm cov}}W\ge
 \sum_{t=0}^{\min(k,s)}(-1)^t\binom{s}{t}w_t
 -\epsilon_k e^{sw}-O(X^{-0.06}).
\]
In the finite model the even truncation at \(k+1\) bounds the
probability of hitting every label from above. By
Lemma~\ref{occupancy} the odd sum is therefore at least
\(e^{-4sw}-\binom{s}{k+1}w^{k+1}\). Using
\((k+1)!\ge((k+1)/e)^{k+1}\), we obtain
\begin{equation}\label{margin}
 \frac{N_{\rm cov}}W\ge e^{-k/25}
 -(e/100)^{k+1}-e^{-99k}-O(X^{-0.06})\gg e^{-k/25}.
\end{equation}
Here the omitted binomial term is zero when \(k\ge s\), including
\(s=0\). The two explicit losses together are below
\(e^{-k/25}/2\) for \(k\ge1\). The final error divided by \(e^{-k/25}\)
tends uniformly to zero since \(k\ll\sqrt{\log X}\).
Every offset in \(\cJ\) has an inert witness, either from the small
primes or from \(I\).

\subsection{From matrices to distinct integers}
For each \(B\) there are at least
\(\alpha_{b,B}|\Gamma_{l_0}|/2\) good classes. Distinct basis lattices
give disjoint matrices. Combining \eqref{margin} with the multiplicity
bound \(e^{400000k}\) of Section~\ref{forms}, the value of \(M_*\)
and \eqref{basis}, we find that for each \(b\)
the count \(N_b\) of distinct integers \(m\) obtained satisfies
\[
 N_b\gg e^{-400001k}\frac Xb V_d\,2^{-\one_{2\mid h}}
 \big(\min_B\alpha_{b,B}\big)
 \prod_{\substack{p\mid h\\p>2}}(1-\chi_p/p),
\]
where the combined factor at 2 is at least \(1/24\).
For inert \(p\mid d\) we have \(p\mid h\), so \eqref{unit} and
\eqref{basis} give \(1+1/p\). For inert \(p\le Y\) outside \(d\)
the factor \eqref{unitreg} is \(1-2/[p(p-1)]\), with product bounded
below by a positive constant, including at 3.

For the split primes factor out
\[
 V_*=\prod_{\substack{p<z\\p\ \mathrm{split}}}
       \frac{p-1}{p+1}(1-2/p^2)\asymp 1/\log z\gg 1/\log X.
\]
Every split \(p\mid d\) is below \(z\) eventually. Dividing the factors
in \eqref{basis}, \eqref{unit} or \eqref{unitreg} by the omitted
factor of \(V_*\) gives
\[
 R_p(b)=\frac{1}{1-2/p^2}
 \begin{cases}
  1-1/p & (p\mid h),\\
  1-2/p & (p\nmid h).
 \end{cases}
\]
The choice \(p\mid b\) has the extra weight \(1/p\).
For \(p\parallel d\) the two contributions add to one since
\((1-1/p)+(1-2/p)/p=1-2/p^2\). For \(p^2\mid d\)
both choices have \(p\mid h\). Consequently
\[
 \sum_b\frac1b\prod_{\substack{p\mid d\\p\ \mathrm{split}}}R_p(b)
 =\prod_{\substack{p^2\mid d\\p\ \mathrm{split}}}
             \frac{1-1/p^2}{1-2/p^2}\ge1 .
\]
Since \(\gcd(m,d_{\rm odd})=b\), different \(b\) give disjoint sets.
We obtain \(\gg e^{-400001k}\SG(d)X/\log X\) distinct isolated pairs
satisfying the squarefreeness tests at every prime below \(z\).

\subsection{The remaining square divisors}
At 2 we have \eqref{two}. For odd \(p\mid d\), the unit conditions
and squarefreeness of \(b\) give valuation at most one at each endpoint.
For odd \(p<z\) outside \(d\), the split or inert endpoint tests
exclude \(p^2\) at either endpoint. Among distinct integers \(m\)
the number lost to the remaining primes is at most
\[
 2\sum_{p\ge z}\lfloor X/p^2\rfloor\ll X/z .
\]
Dividing by the preceding lower bound costs at most a constant times
\[
 (\log X)\exp(400001 k-38\sqrt{\log X})=o(1)
\]
by \eqref{cutoff}, \(k\le10^{-7}\sqrt{\log X}\) and \(\SG(d)\ge1\).
Since \(k\le K(1+H^2/\log X)+2\), absorbing the absolute factor
\(e^{-400001(K+2)}\) proves \eqref{quantitative} with \(B_0=400001K\).
This finishes the proof of Theorem~\ref{main}.

\subsection{Size of the constants}\label{constants}
To illustrate the loss in \eqref{quantitative}, one admissible choice is
\[
 c_0=10^{-11},\qquad B_0=10^{20}.
\]
We give the details to separate the dependence on \(H\) from the
absolute implied constant. No optimality is intended.

By \(u_p\ge1/p\) and \(Y<z\),
\[
 \rho_2 w\le\prod_{\substack{p<z\\p\ \mathrm{inert}}}(1-1/p).
\]
For \(z\ge100\) set \(\sigma=1+3/\log z\) and
\(T=\prod_{p\ \mathrm{inert}}(1-p^{-\sigma})^{-1}\). Euler products give
\[
 T^2=\frac{(1-2^{-\sigma})\zeta(\sigma)}{L(\sigma,\chi_4)}
       \prod_{p\ \mathrm{inert}}(1-p^{-2\sigma})^{-1}
 \ge \frac{\log z}{6},
\]
since \(0<L(\sigma,\chi_4)\le1\) by alternation and
\(\zeta(\sigma)\ge1/(\sigma-1)\) by integral comparison.
For \(p\in[z^{2^i},z^{2^{i+1}})\) one has
\(p^{-\sigma}\le p^{-1}e^{-3\cdot2^i}\). The reciprocal prime sum in
each such interval is at most 4 by the proof of Lemma~\ref{bon}. Hence
\[
 \log\prod_{\substack{p\ge z\\p\ \mathrm{inert}}}(1-p^{-\sigma})^{-1}
 \le\frac{400}{99}\sum_{i\ge0}e^{-3\cdot2^i}
 \le\frac{400}{99(e^3-1)} .
\]
Since \(1-1/p\le1-p^{-\sigma}\), removing this tail from \(T\) gives
\[
 \rho_2 w\le\frac{\sqrt6\,\exp(400/(99(e^3-1)))}{\sqrt{\log z}}
 <\frac4{\sqrt{\log z}} .
\]
Now \eqref{remaining} and \eqref{cutoff} give
\(sw\le144\sqrt{260000}\,H\sqrt{k/\log X}\), so
\(A_1=10^5\) and \(K=10^{14}\) suffice. Then \(Kc_0^2=10^{-8}\)
and \(400001K<10^{20}\), allowing the displayed choice of \(B_0\)
by weakening the bound. The implied constant still absorbs
\(e^{-400001(K+2)}\). These values illustrate an asymptotic estimate.
We give no numerical threshold for \(X\) or optimized exponent of
\(\log X\) in the range of \(H\).

\section{Spacing and interval counts}

\begin{proof}[Proof of Corollary~\ref{spacing}]
Summing the lower bound of Theorem~\ref{main} over
\(1\le d\le\sqrt{\log X}\) gives \(\gg X/\sqrt{\log X}\)
distinct left endpoints, since each has a unique successor.
Together with Section~\ref{short} this gives
\(N(X)\asymp X/\sqrt{\log X}\), hence \(a_X\asymp\sqrt{\log X}\).
The next sum of two squares after \(X\) is at most \(X+O(\sqrt X)\)
by taking a square. Thus the first moment of \(\mu_X\) is \(1+o(1)\)
by telescoping. This gives tightness.

For \(Y_1\ge2\) the divisor expansion gives
\[
 \sum_{d\le Y_1}\SG(d)=
 \sum_{\substack{r\le Y_1\\r\ \mathrm{squarefree}\\p\mid r\Rightarrow p\ \mathrm{inert}}}
 \frac1r\left\lfloor\frac{Y_1}{r}\right\rfloor
 =Y_1\prod_{p\ \mathrm{inert}}(1+p^{-2})+O(\log(2Y_1)).
\]
Fix \(0\le u<v\le B\). Use Theorem~\ref{main} with \(C\)
large enough to cover \(d\le Ba_X\). The upper bound from
Section~\ref{short} applies to all positive left endpoints up to \(X\).
The one gap starting at zero has mass \(1/N(X)=o(1)\).
The sum \(\sum_{ua_X<d\le va_X}\SG(d)\) is asymptotic
to \((v-u)a_X\prod_{p\ \mathrm{inert}}(1+p^{-2})\), and
\(a_X X/(N(X)\log X)=a_X^2/\log X\asymp1\).
Summing over \(ua_X<d\le va_X\) gives
\[
 c_B(v-u)\le\liminf_{X\to\infty}\mu_X((u,v])
 \le\limsup_{X\to\infty}\mu_X((u,v])\le C_B(v-u)
\]
for constants independent of \(u,v\). The same bounds hold with
either endpoint included or excluded since single gaps have mass
\(o(1)\), by \(\SG(d)\le\sum_{r\le d}1/r\ll\log(2d)\).
For a weak limit \(\mu\), the Portmanteau inequality on relatively
open intervals gives \(\mu(I)\le C_B |I|\) inside \([0,B)\).
Taking \(I=[0,\delta)\) also rules out an atom at zero. As \(B\)
is arbitrary, there are no atoms. Every bounded interval is thus
a continuity set, and both inequalities pass to the limit. They give absolute continuity and the stated density
bounds by differentiation.

For the square torus use the normalization of Rudnick and
Uebersch\"ar \cite[(1.3)--(1.8)]{RU}. The distinct unperturbed
eigenvalues are \(s_j\), up to a common scale. The new eigenvalues
\(\lambda_j\) interlace with them, with \(d_j=s_j-\lambda_j\ge0\).
For a fixed coupling parameter their Theorem~1.1, with
\cite[(1.9)--(1.12)]{RU}, gives
\[
 \frac{\sum_{\lambda_j\le X}d_j}{\sum_{s_j\le X}(s_{j+1}-s_j)}
 \longrightarrow 0 .
\]
The denominator is \(X+O(\sqrt X)\) by telescoping. Since
\(s_j\le X\) implies \(\lambda_j\le X\) and \(d_j\ge0\), it follows that
\(\sum_{s_j\le X} d_j=o(X)\). We have
\[
 |(\lambda_{j+1}-\lambda_j)-(s_{j+1}-s_j)|\le d_{j+1}+d_j .
\]
The extra terminal term is \(O(\sqrt X)\) by interlacing and the
bound from squares. Hence the mean absolute difference of normalized
spacings is \(o(1)\). Interlacing changes the index cutoff by at most
one, and both mean spacings are asymptotic to \(a_X\) by telescoping.
Testing against bounded Lipschitz functions proves that the two families
have identical weak limits along every convergent subsequence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{intervals}]
Take \(C=5\lambda\) in Theorem~\ref{main}. For \(1\le d\le L/2\)
each isolated pair gives \(L-d\) intervals \((t,t+L]\) containing
exactly its two points. Each such interval determines the pair, so
summing gives \(\gg_\lambda L^2 X/\log X\) intervals.
For \(2L\le d\le3L\), the \(L\) choices \(m-L\le t<m\)
give just the left endpoint. The \(d-L\) choices \(m\le t<m+d-L\)
give an empty interval. In the first case the single point determines
its successor. In the second the bounding gap is unique. All starts
lie in \([1,X]\) for large \(X\). Summing gives \(\gg_\lambda X\)
starts in each case.
\end{proof}

\renewcommand{\bibliofont}{\small}

\end{document}